\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=135mm,textheight=202mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{24,45,68}
\definecolor{sea}{RGB}{3,93,91}
\definecolor{rust}{RGB}{151,66,30}
\hypersetup{pdftitle={Sharp separation of border and Hilbert-Mumford subrank},pdfauthor={},pdfsubject={Tensor restrictions and one-parameter degenerations},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}

\newcommand{\FF}{\mathbb F}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\gr}{\operatorname{GR}}
\newcommand{\ar}{\operatorname{AR}}
\newcommand{\sr}{\operatorname{SR}}

\newcommand{\co}{\operatorname{codim}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\cT}{\mathcal T}

\newcommand{\cD}{\mathcal D}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doo}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Sharp separation of border and\\[3pt] Hilbert--Mumford subrank\par}
\end{center}

\begin{abstract}
How much can a tensor gain by allowing arbitrary degenerations in place of a single one-parameter subgroup? For three-tensors of smallest side at most $r$, the maximum ratio of border subrank to Hilbert--Mumford subrank has order $\sqrt r$. In every fixed order $d\ge3$ the answer is $\Theta_d(r^{(d-2)/(d-1)})$. The same growth holds for the ratio of the ordinary subrank of two identical summands to twice the Hilbert--Mumford subrank of one.

For each sufficiently large $r$ one concise zero-one tensor realizes both bounds over every field simultaneously. It has border subrank $r$, ordinary and Hilbert--Mumford subrank of order $r^{1/(d-1)}$, and ordinary subrank $r+O_d(r^{1/(d-1)})$ on two copies. The border restriction and the exact two-copy restriction are defined over the integers.

Two blocks share coefficients to permit cancellation along a moving restriction. Triangular elimination on weighted frames exposes enough independent entries to rule out large one-parameter limits. A split of the first slot lets an arithmetic Nullstellensatz control exceptional primes while leaving fresh coefficients to test them. This works uniformly under sparse changes in three blocks. We also give a quantitative proof of the geometric rank bound of Chen and Ye used for optimality.
\end{abstract}

\clearpage
\thispagestyle{plain}
\tableofcontents

\subsection*{Guide to the proofs}

Sections~2--7 construct the examples. Sections~8 and~9 give the matching upper bounds, with Section~9 needed only for ordinary subrank over finite fields. Sections~10--12 treat perturbations, powers and the cost of sparse edits.
\clearpage

\section{Main results}\label{sec:main}

The diagonal tensor of size $s$ is the multilinear form
\[
 \Delta_s(x_1,\ldots,x_d)=\sum_{i=1}^s x_{1,i}\cdots x_{d,i}.
\]
A restriction is a substitution of a linear map in each argument. Over a field $F$ let $Q_F(T)$ be the largest size of a diagonal obtainable by restriction from $T$. We allow size zero. Two geometric variants test the diagonal over an algebraic closure $K$ of $F$.

\begin{itemize}
\item For border subrank $B(T)$, take the Zariski closure of the set of restrictions over $K$ to the target format before testing membership.
\item For Hilbert--Mumford subrank $H(T)$, use limits at zero under algebraic one-parameter subgroups of the product of general linear groups. The target is equivalent to a diagonal padded with zeros. Fixed changes of bases are allowed.
\end{itemize}

The inequalities
\begin{equation}\label{eq:chain}
 Q_F(T)\le Q_K(T)\le H(T)\le B(T)\le m(T)
\end{equation}
hold with $m(T)$ the smallest side of the given format. Section~\ref{sec:frames} spells out the one-parameter condition, including the effect of basis changes. The direct sum $S\oplus T$ uses disjoint summands in \emph{each} slot and has no mixed terms.

\begin{theorem}[Extremal ratios]\label{thm:ratios}
Fix $d\ge3$. For $r\ge1$ and any field $F$, range over all nonzero order-$d$ tensors $X$ over $F$ with $m(X)\le r$. Then
\begin{align}
 \max_X\frac{B(X)}{H(X)}
     &\asymp_d r^{(d-2)/(d-1)},\label{eq:ratioB}\\
 \max_X\frac{Q_F(X\oplus X)}{2H(X)}
     &\asymp_d r^{(d-2)/(d-1)}.\label{eq:ratioQ}
\end{align}
The constants are independent of the field. Both estimates remain true on replacing $H(X)$ by $Q_F(X)$ or $Q_K(X)$. They hold even if one restricts the maxima to concise binary tensors.
\end{theorem}

Here $f\asymp_d g$ means two inequalities up to positive factors depending only on $d$. A binary tensor has entries in $\{0,1\}$. A tensor is concise if no nonzero vector in any one slot annihilates the tensor, equivalently each one-slot flattening has full rank. The maxima exist since the numerators and denominators take values in bounded sets of positive integers. For the restricted families there is always the one-dimensional diagonal.

The upper bounds follow from the theorem of Chen and Ye \cite[Theorem~1.3]{CY2} that geometric rank is $O_d(Q_F^{d-1})$, and the properties of geometric rank in \cite{KMZ}. We give a proof in Sections~\ref{sec:rank} and~\ref{sec:finite}. The main issue is to achieve the lower bounds under all of the restrictions simultaneously.

\begin{theorem}[One tensor for all fields]\label{thm:one}
Put $a=1/(d-1)$ for $d\ge3$. For every sufficiently large integer $r$ there is a binary integral tensor $T$ of format
\begin{equation}\label{eq:format}
 \underbrace{r\times\cdots\times r}_{d-2}\times 2r\times 2r
\end{equation}
which is concise over every field. For every field $F$, with $K=\overline F$, it satisfies
\begin{align}
 \floor{(r/4)^a}&\le Q_F(T)\le Q_K(T)\le H(T)\le C_d r^a,
       \label{eq:Qsmall}\\
 B(T)&=r,\qquad B(T\oplus T)=2r,\label{eq:Bmax}\\
 r&\le Q_F(T\oplus T)\le H(T\oplus T)\le r+H(T).
       \label{eq:two}
\end{align}
There is a Laurent polynomial restriction over $\Z$ giving $\Delta_r+tA$ for some integral tensor $A$. Both lower bounds on ordinary subrank are realized by integral linear maps.
\end{theorem}

The restriction to two copies uses just coordinate choices and signs. In order three, this gives two different ways to pass from a one-copy value of order $\sqrt r$ to a target of size $r$. In one, the tensor is fixed and the input subspaces move with a parameter. In the other, the maps are fixed and two identical copies are used. Even if we allow \emph{one} algebraic one-parameter subgroup to choose the limit on both copies jointly, the upper bound in \eqref{eq:two} still applies.

Theorem~\ref{thm:one} also determines a field-independent extremal exponent in a different parametrization. For nonzero order-$d$ tensors with $H(X)\le h$, the largest possible $B(X)$ and the largest possible $Q_F(X\oplus X)$ are both $\asymp_d h^{d-1}$. Indeed the upper bound follows from geometric rank, and for large $h$ one may take $r=\floor{(h/C_d)^{d-1}}$ in the theorem. In particular no exponent strictly below $d-1$ can suffice even with constants that depend on $F$.

\subsection{Relation to earlier work}

Biaggi, Chang, Draisma and Rupniewski \cite[\S7(3)]{BCDR} asked whether the middle geometric inequality $H\le B$ can be strict. In the earlier preprint \cite{GB} a pair of coupled substitutions gave strict examples of orders six and eight. That work also studied the common leading scale of generic border and Hilbert--Mumford subrank. A strict example in order three and unbounded separation were left open there. Theorem~\ref{thm:one} gives both and proves sharp growth in every fixed order. For matrices the three geometric notions reduce to ordinary matrix rank by the determinantal equations.

The order of generic subrank was determined by Derksen, Makam and Zuiddam \cite{DMZ}. See also the exact generic results in \cite{PSS}. The order of generic border subrank was determined in \cite{BCDR}. In equal sides $n$ over an algebraically closed field these orders are $n^{1/(d-1)}$ for fixed $d\ge3$. In the present construction the one-parameter value remains at this scale while the unrestricted border value reaches the flattening bound. Thus a comparison of generic values by itself would miss the extremal ratio.

The distinction between a general orbit degeneration and a limit by a cocharacter has a longer history in invariant theory. The Hilbert--Mumford criterion for instability and its refinements \cite{MFK,Kempf,BHMR} have a different target condition from obtaining one specified nonclosed orbit. In tensor theory, Chang \cite{Chang} studied maximal border subrank and one-parameter limits. The generalized criterion in \cite{BCDR} gives powerful control on dimensions of border subrank loci. Our argument uses the extra conditions imposed by a cocharacter on the \emph{source} tensor. It tests where a padded diagonal can occur in a weight decomposition of that tensor after a fixed basis change.

One should also separate symmetric restrictions from independent substitutions. In the symmetric setting of Biaggi, Draisma, de Nooij and van Santen \cite{BDNS}, symmetric Hilbert--Mumford subrank agrees with symmetric subrank. The example of a ternary quintic in that paper concerns a different group action. For symmetric subrank and its applications see \cite{CFTZ}. In our construction the last two substitutions are related along one curve, but they are completely independent in every upper-bound test.

For direct sums, Derksen, Makam and Zuiddam \cite[\S5]{DMZ} obtain large gains from two different tensors. Cui \cite{Cui} prescribes excess subrank on repeated direct sums and gives a maximum gain formula with a variable auxiliary summand. Our question fixes the auxiliary summand to be the very same tensor and compares with the stronger single-copy invariant $H$. The numerator in \eqref{eq:ratioQ} is an ordinary subrank over the ground field, including in characteristics two and three.

The optimal degree of the general geometric rank estimate is due to Chen and Ye. Their first paper \cite{CY1} gives the quadratic bound in order three. Their subsequent work on completeness indices \cite{CY2} establishes the degree $d-1$ bound in every order, settling the polynomial questions of \cite[\S8]{CY1}. We use that result as context for the optimality claim. Our proof includes a rectangular version with prescribed positions and explicit numerical bounds, so the proof of the two extremal estimates does not require any unspecified comparison constant.

\subsection{Structure of the argument}

The construction has four ingredients. First, a zero block and two equal blocks make a moving restriction possible. Replacing one of the equal blocks by its translate changes the tensor reached by the curve. Second, a cocharacter limit forces many prescribed entries on independent frames. Elimination, in the order of the weights, finds a large common set of labels on which the repeated block causes no loss of independent equations.

Third, the projected incidence needs a degree estimate as well as a dimension estimate. The coefficient grid has only two points in each coordinate. A direct total-degree bound on the incidence can lose more than the gain from codimension. A change of powers after taking suitable linear sections keeps the loss small.

Fourth, we reveal the coefficients in two stages. Failure of a frame test over the complex numbers in the first stage leaves finitely many possible residue characteristics. An arithmetic Nullstellensatz bounds their number. The remaining coefficients are independent, with enough variation to rule out \emph{geometric} frames over every residue characteristic on this list.

A useful feature is that the estimates can be made before choosing the translated block. Section~\ref{sec:sparse} constructs a single pair of binary arrays that works for every sufficiently sparse target. Section~\ref{sec:slice} considers a separate notion of robustness under perturbations of low slice rank. Section~\ref{sec:powers} gives consequences for grouped powers and direct sums.

\section{Moving two input spaces}\label{sec:blocks}

Let $E=F^r$. Write $z=(z_1,\ldots,z_{d-2})$ with each $z_i$ in $E$. The last two spaces are copies of $E\oplus E$, written as $(u,u')$ and $(v,v')$. For $d$-linear forms $X,Y,A$ on copies of $E$ define
\begin{align}
 &\cT(X,Y,A)\big(z,(u,u'),(v,v')\big)\notag\\
 &\quad=X(z,u,v')+Y(z,u',v)+A(z,u',v').\label{eq:block}
\end{align}
In particular the upper left block is always zero. The orientation of the blocks matters. We regard the first of the doubled spaces as indexing rows, the second as indexing columns.
\[
 \cT(X,Y,A)=
  \begin{pmatrix}0&X\\ Y&A\end{pmatrix}.
\]
This notation leaves $z$ implicit. A formula in these blocks is an equality of multilinear forms, including over finite fields. We will use the same notation over rings.

\begin{proposition}[Two cancellation identities]\label{prop:cancel}
Put $T=\cT(X,Y,A)$ and $D=Y-X$. Then $T$ has the following three restrictions.
\begin{enumerate}
\item On a single copy there is a restriction to $A$.
\item On a single copy over the Laurent polynomial ring there is a restriction to $D+tA$.
\item On $T\oplus T$ there is an exact restriction to $D$ over the original ring.
\end{enumerate}
These identities are valid over every commutative ring with identity.
\end{proposition}

\begin{proof}
Use $(0,u),(0,v)$ for the first assertion. For the second, substitute $(-u,tu)$ and $(v,tv)$ in the two doubled slots. The three terms in \eqref{eq:block} become
\[
 -tX(z,u,v),\qquad tY(z,u,v),\qquad t^2 A(z,u,v).
\]
Replace $z_1$ by $t^{-1}z_1$ to get the asserted expression. This uses $d\ge3$.

For the third restriction duplicate $z_j$ into the two copies of its space for every $j$. In the first summand take $(0,u),(v,0)$. In the second take $(-u,0),(0,v)$. The first summand contributes $Y(z,u,v)$ and the second contributes $-X(z,u,v)$. No interpolation or division is required.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \xx/\lab in {0/one copy,5.75/two copies}{
\node[font=\small\bfseries,text=ink] at (\xx+1.7,4.95) {\lab};
\draw[ink] (\xx,0) rectangle ++(3.4,3.4);
\draw[ink] (\xx,1.7)--++(3.4,0);
\draw[ink] (\xx+1.7,0)--++(0,3.4);
\node at (\xx+.85,2.55) {$0$};
}
\fill[sea!10] (.03,.03) rectangle (1.67,1.67);
\fill[sea!10] (1.73,1.73) rectangle (3.37,3.37);
\fill[rust!10] (1.73,.03) rectangle (3.37,1.67);
\node at (.85,4) {$v$};\node at (2.55,4) {$tv$};
\node at (-.49,2.55) {$-u$};\node at (-.49,.85) {$tu$};
\node[sea] at (.85,.85) {$tY$};\node[sea] at (2.55,2.55) {$-tX$};
\node[rust] at (2.55,.85) {$t^2 A$};
\node at (1.7,-.56) {$tD+t^2 A$};
\fill[sea!10] (5.78,.03) rectangle (7.42,1.67);
\fill[sea!10] (7.48,1.73) rectangle (9.12,3.37);
\node[align=center,sea] at (6.60,.85) {$Y$\\[-2pt]\scriptsize first};
\node[align=center,sea] at (8.30,2.55) {$-X$\\[-2pt]\scriptsize second};
\node[gray] at (8.30,.85) {$0$};
\node at (7.45,-.56) {$D$};
\end{tikzpicture}
\caption{Contributions to the same target. On the left the first-slot rescaling has yet to be applied. On the right each shaded block is read from its own copy.}\label{fig:blocks}
\end{figure}

\subsection{The binary condition}

Take $D=\Delta_r$. One way to enforce $Y-X=D$ integrally is to choose $X$ binary with zeros on the diagonal and to set $Y=X+D$. In the argument below we begin with an entirely random binary $X_0$ and alter one entry of one block at each diagonal position. Specifically, start with $(X_0,X_0,A)$ and put
\begin{equation}\label{eq:diag}
 (X_I,Y_I)=
 \begin{cases}
  (0,1)& I=(i,\ldots,i),\\
  ((X_0)_I,(X_0)_I)&\text{otherwise}.
 \end{cases}
\end{equation}
These prescriptions keep every entry binary, also after reduction modulo any prime. In characteristic two the minus in the substitution becomes a plus and the repeated contributions still cancel.

Every $D$ with entries in $\{0,1,-1\}$ can be treated in this way. At a negative entry use $(1,0)$ instead of $(0,1)$. At each position of $\supp D$ exactly one of the original two bits changes. This permits the target to be chosen \emph{after} the two random arrays if the frame bound holds simultaneously for sufficiently many edits.

\subsection{Flattenings and maximality}

A flattening in slot $j$ is the map taking an input vector to the $(d-1)$-linear form obtained by evaluating at that vector. Restricting the original form precomposes this map with a linear map in its domain and postcomposes it with a tensor product of maps on the other slots. Neither operation can increase rank. Since rank bounds are cut out by minors, they also hold on the closure of the restriction image in any fixed format.

For any field the curve in Proposition~\ref{prop:cancel} gives a border restriction over its algebraic closure. Indeed the parameter values $t\ne0$ give honest restrictions and are dense in the affine line over the algebraic closure. When $D=\Delta_r$, the rank of its first flattening is $r$. As the first side of the source has size $r$, the border subrank must be precisely $r$. Taking two copies of the curve simultaneously and using the first flattening of size $2r$ proves $B(T\oplus T)=2r$.

This reasoning explains the use of a Laurent polynomial restriction over a finite field. It does not identify a Zariski closure of a finite set of ground-field points with a curve. The equality in the Laurent polynomial ring is defined over the smaller field, and the geometric membership assertion is made after extension.

\subsection{Which coefficients are free?}

On an arbitrary choice of coordinate subspaces supported in the first components of both doubled slots, the tensor vanishes. This means that an estimate for completely random tensors in the ambient format has no direct application. Even on frames with large projections on the other components, the repeated $X_0$ in \eqref{eq:diag} creates relations among coefficients. The important fact is that any proposed cocharacter limit contains a large subframe on which the relations disappear for the purpose of testing that limit. We establish this fact next.

\section{Cocharacters and weighted frames}\label{sec:frames}

Let $K$ be algebraically closed for this section. Write $V_j$ for the input spaces and $T\in\bigotimes_j V_j^*$. A cocharacter of the product group is a homomorphism of algebraic groups from $\Gm$ to $\prod_j\GL(V_j^*)$. We act on the tensor product via the factor actions. Equivalently one may take the contragredient of an action on input spaces. The convention here is that a coefficient with character $t^b$ is multiplied by $t^b$.

A limit at zero means extension of the orbit map on $\Gm$ to the affine line. The number $H(T)$ is the maximum $h$ for which such a limit has the form
\begin{equation}\label{eq:target}
 U=\sum_{i=1}^h\ell_{1,i}\otimes\cdots\otimes\ell_{d,i},
 \qquad \ell_{j,1},\ldots,\ell_{j,h}\ \text{independent in }V_j^*.
\end{equation}
A change of basis on $T$ may be conjugated into the cocharacter and absorbed into the final $\ell_{j,i}$. Thus this is the same definition if changes of basis at the source and at the target are allowed separately.

For $I=(i_1,\ldots,i_d)$ in $[s]^d$, write $\delta_I=1$ if all its indices are equal, and $\delta_I=0$ otherwise. Here and below $[s]=\{1,\ldots,s\}$.

\begin{definition}\label{def:frame}
A weighted frame of length $s$ consists of independent lists $b_{j,1},\ldots,b_{j,s}$ in $V_j$, one in each slot, and an integer array $(w_{j,i})$ with
\begin{equation}\label{eq:weights}
 \sum_{j=1}^d w_{j,i}=0\qquad (1\le i\le s).
\end{equation}
It passes the test for $T$ if
\begin{equation}\label{eq:test}
 T(b_{1,i_1},\ldots,b_{d,i_d})=\delta_I
 \quad\text{whenever}\quad w(I):=\sum_j w_{j,i_j}\le0 .
\end{equation}
\end{definition}

\begin{proposition}[Frame criterion]\label{prop:frame}
For $d\ge3$ one has $H(T)\ge s$ if and only if a weighted frame of length $s$ passes the test.
\end{proposition}

\begin{proof}
Suppose first that a cocharacter $\lambda$ has a limit $U$ as in \eqref{eq:target} with $h\ge s$. It fixes $U$ since replacing $t$ by $ct$ for any $c\in K^\times$ leaves the limit unchanged. We will choose bases in which the summands of $U$ are matched eigenvectors.

Fix two distinct slots $j,k$. The image of the flattening to $V_j^*\otimes V_k^*$ is the span of the matched pairs $\ell_{j,i}\otimes\ell_{k,i}$. To see equality, choose a vector dual to $\ell_{a,i}$ in each remaining slot $a$. At least one such slot exists, so the contraction isolates label $i$. The only projective rank-one points in this span are the matched lines themselves. Indeed, a linear combination has matrix rank equal to the number of nonzero coefficients, by independence in both slots.

The two-slot action preserves the flattening image and preserves matrix rank. It therefore permutes this finite set of projective points. The orbit of a point under the connected group $\Gm$ is connected and hence a single point. Each matched line is invariant. The uniqueness of the two factor lines of a nonzero pure tensor implies that each $\ell_{j,i}$ spans an invariant line in its own slot. This argument uses only the reduced set of lines and is valid in positive characteristic.

Representations of a split torus decompose into character spaces over any field. For $\Gm$ this follows by expanding the action on a vector as a Laurent polynomial in $t$ and using $\lambda(ct)=\lambda(c)\lambda(t)$ to compare coefficients. The action on the coefficient of $t^b$ is multiplication by $c^b$. Extend the indicated independent eigenvectors to eigenbases, and let $b_{j,i}$ be the dual input vectors. Every coefficient of $T$ is now multiplied by a power of $t$ equal to the sum of the corresponding weights. A nonzero coefficient of negative weight would prevent a limit. At weight zero the coefficients must give \eqref{eq:target}. Since all matched terms survive, their weights sum to zero in each column. Retaining any $s$ matching labels yields \eqref{eq:test}.

Conversely extend the given lists to bases of the input spaces. Assign the weights in \eqref{eq:weights} to the dual basis vectors. For the extra basis vectors use a common integer greater than $d$ times the maximum absolute value of the original weights, and positive. Every term involving an extra index then has positive total weight. Condition \eqref{eq:test} eliminates every negative exponent and identifies the surviving terms with the padded diagonal. These integral weights define a cocharacter.
\end{proof}

In particular any exact diagonal restriction over $K$ uses independent lists since each flattening of the target has full rank. Taking all weights zero gives $Q_K\le H$. A cocharacter limit may be followed by a fixed restriction to the matching labels, so $H\le B$. This completes the proof of \eqref{eq:chain}.

\begin{remark}\label{rem:dep}
Even without assuming independent lists, equations \eqref{eq:weights} and \eqref{eq:test} force independence. In a nonzero dependence in one slot choose an index of maximum weight among its nonzero coefficients. Substitute the matching vectors with that index in all other slots. The chosen summand evaluates to its nonzero coefficient. All other terms in the dependence evaluate to zero since the tuples are unmatched and have nonpositive weight. This is a contradiction.
\end{remark}

\subsection{Strict order within each slot}

\begin{lemma}[Removing ties]\label{lem:ties}
The frame criterion is unchanged if we require distinct weights within each slot and nonzero total weight at every unmatched tuple.
\end{lemma}

\begin{proof}
Work in the real linear subspace cut out by \eqref{eq:weights}. Preserve all strict signs by staying sufficiently close to the given array. Equality of weights at two distinct labels of one slot cuts out a proper hyperplane. To see the same for $w(I)=0$ at an unmatched tuple, choose two slots whose labels differ. In the column of the first label vary these two rows by opposite increments. The column sum is preserved while $w(I)$ changes.

Finitely many proper hyperplanes can be avoided by a nearby rational array in this rational vector space. Clearing positive denominators gives integer weights. Each previously tied unmatched coefficient was zero by \eqref{eq:test}, so either of its two new strict signs is allowed.
\end{proof}

\begin{lemma}[Triangular operations]\label{lem:tri}
A passing frame is preserved by adding to any vector a combination of vectors of strictly smaller weight in the same slot. For any linear map out of that slot, one may arrange that the nonzero images of the frame vectors are independent.
\end{lemma}

\begin{proof}
In any evaluation prescribed by \eqref{eq:test}, each added term has strictly negative total weight. Its tensor entry was zero. The triangular change of vectors preserves independence. Order the vectors by increasing weight using Lemma~\ref{lem:ties}. If the next image lies in the span of the retained earlier images, subtract a suitable linear combination of the earlier vectors to make its image zero. Otherwise retain the image.
\end{proof}

Only operations in a \emph{single} slot are needed at each step. The orders used in different slots need not agree. The labels of the matching diagonal are never permuted independently in different slots.

\section{Independent variation on a subframe}\label{sec:variation}

In this section we treat all three blocks as forms over $K$ and set
\begin{equation}\label{eq:edit}
 T=\cT(X_0+R_1,X_0+R_2,A_0+R_3).
\end{equation}
The two arrays $X_0,A_0$ vary freely. The $R_i$ may be fixed for now. Later we will allow all values of a prescribed number of entries of the $R_i$ as additional parameters.

\begin{lemma}[An independent projection]\label{lem:projection}
Suppose $H(T)\ge2q-1$. Then $T$ admits a passing frame of length $q$ with one of the following properties.
\begin{enumerate}
\item In the penultimate slot the projections onto the $u'$ coordinates are independent.
\item In the last slot the projections onto the $v'$ coordinates are independent.
\end{enumerate}
\end{lemma}

\begin{proof}
Begin with length $2q-1$. Apply Lemma~\ref{lem:tri} to the two indicated projections, independently. At every label at least one projected vector is nonzero. Otherwise both arguments in the doubled slots are in the first component at that label, and the matching evaluation vanishes by the zero block in \eqref{eq:block}. Thus one list of projections has at least $q$ nonzero terms. They are independent by the elimination. Retain those $q$ labels in every slot, including the same weights, and renumber.
\end{proof}

For fixed length-$q$ frames write the matrices of the last two lists of vectors by stacking their components,
\[
 \begin{pmatrix} U\\U'\end{pmatrix},
 \qquad \begin{pmatrix} V\\V'\end{pmatrix}.
\]
Each block has $r$ rows and $q$ columns. We call a frame admissible here if every list is independent and at least one of $U',V'$ has rank $q$. No weight conditions are included in this use of admissibility.

\begin{lemma}[Freedom of all evaluations]\label{lem:freedom}
For any admissible frame the linear map from the entries of $X_0,A_0$ to the array of evaluations of $\cT(X_0,X_0,A_0)$ on this frame is surjective onto $K^{[q]^d}$.
\end{lemma}

\begin{proof}
Take an arbitrary tuple of labels in the first $d-2$ slots. Independence of each of the first lists gives multilinear forms on those slots with prescribed values at every such tuple, by extending the lists to bases. Thus for the fixed tuple, independently of all others, the two arrays can supply arbitrary $r$ by $r$ matrices $P,S$ on the final two slots. The output matrix for the tuple is
\[
 U^{\mathsf T}PV'+(U')^{\mathsf T}PV+(U')^{\mathsf T}SV'.
\]
If a matrix $M$ annihilates this expression under the coordinate pairing for every $P,S$, then
\begin{equation}\label{eq:ann}
 U'M(V')^{\mathsf T}=0,\qquad UM(V')^{\mathsf T}+U'MV^{\mathsf T}=0.
\end{equation}
If $U'$ has full column rank, a left inverse in the first equation gives $M(V')^{\mathsf T}=0$. The second then yields $MV^{\mathsf T}=0$. Independence of the stacked last frame gives $M=0$. If $V'$ has full column rank, apply a right inverse of $(V')^{\mathsf T}$ to obtain $U'M=0$ and then $UM=0$. The penultimate frame is independent, again giving $M=0$. Nondegeneracy of the coordinate pairing proves the assertion in all characteristics.
\end{proof}

The role of $A_0$ is visible in the first equation of \eqref{eq:ann}. It removes one of the terms in the second equation. Without this independent block the two occurrences of $P$ can cancel when tested against an annihilator. For example take $U=U'=V=I_r$, $V'=-I_r$ and $q=r$. The whole $P$ contribution vanishes. These are admissible frames even though both primed projections are invertible.

\subsection{Variation in selected first coordinates}

Write $J\subseteq[r]$ for a coordinate set in the first slot, and $\pi_J$ for coordinate projection. The following versions will let us separate two groups of arithmetic tests.

\begin{corollary}\label{cor:first}
The conclusion of Lemma~\ref{lem:freedom} still holds if one varies only the parameters with first index in $J$, provided that the first frame projects to an independent list under $\pi_J$. It also holds if one deletes the coordinates in $J$ from the first slot and the corresponding parameters, for any admissible frame in the smaller format.
\end{corollary}

\begin{proof}
For the first case the dual forms selecting a first-slot label can be taken in the span of the coordinate functions indexed by $J$. For the second case choose the dual forms in the smaller first slot. The proof of \eqref{eq:ann} is unchanged.
\end{proof}

\subsection{How many entries must agree?}

\begin{lemma}[Rotation count]\label{lem:rotation}
For any length-$q$ array of weights satisfying \eqref{eq:weights}, the set
\[
  \cD(w)=\{I\in[q]^d:w(I)\le0\}
\]
has size at least $m=\ceil{q^d/d}$.
\end{lemma}

\begin{proof}
For a tuple $I$ add the weights of the $d$ cyclic rotations of its entries, with repetition if its period divides $d$. Each label in $I$ is used in all $d$ slots over the rotations, so the sum is zero by \eqref{eq:weights}. Thus at least one rotation is in $\cD(w)$. Summing over all $I$ and using that each rotation permutes the tuples gives $d|\cD(w)|\ge q^d$.
\end{proof}

The cardinality lower bound can be weak for many individual patterns. A crude lower bound is useful here because we also need an upper bound on the number of patterns.

\begin{lemma}[Pattern count]\label{lem:pattern}
It suffices in the frame criterion to consider at most
\begin{equation}\label{eq:count}
 L(q)=\sum_{j=0}^{dq}\binom{q^d}{j}=2^{O_d(q\log(2q))}
\end{equation}
sets $\cD(w)$, even if one also needs distinct weights within each row.
\end{lemma}

\begin{proof}
In a real vector space of dimension at most $dq$ defined by \eqref{eq:weights}, there are at most $q^d$ proper hyperplanes from unmatched tuple weights. The number of open chambers of $h$ hyperplanes in dimension $b$ is at most $\sum_{j=0}^b\binom hj$. Indeed the last hyperplane adds at most the number of chambers in its induced arrangement in dimension $b-1$, giving the binomial recurrence. Coincident hyperplanes can be ignored. Within any open chamber, one can choose rational weights avoiding the finitely many proper hyperplanes of same-row ties. Lemma~\ref{lem:ties} shows that no solutions are lost in using these chambers. Matched tuples always have weight zero. Finally the sum in \eqref{eq:count} is bounded by $(dq+1)(q^d)^{dq}$.
\end{proof}

We weaken the test for each such pattern by retaining only its first $m$ tuples in lexicographic order. The right-hand sides on them are the corresponding $\delta_I$. Even though we keep fewer equations, we will require the frame lists and the specified primed projection to be independent when testing this weaker system. The weakened system is used only as a necessary consequence of a larger passing frame. In particular we never use the weakened equations alone to infer independence.

\subsection{The dimension estimate}

The parameter space for $X_0,A_0$ has dimension $N=2r^d$. The full affine space of frame lists has dimension
\begin{equation}\label{eq:p}
 p=(d+2)rq .
\end{equation}
Fix one primed projection that must have full column rank. The independence tests specify an open subset in this space. On this open set the $m$ evaluation equations have rank $m$ as affine equations on the $N$ parameters by Lemma~\ref{lem:freedom}. Nonempty fibers over frames are therefore affine spaces of dimension $N-m$, and in fact every such fiber is nonempty. The rank statement also holds with $b$ coefficients of the $R_i$ as additional free variables on the frame side.

Consequently the closure of the exceptional set in parameter space has codimension at least $m-p-b$. In the case of fixed $R_i$, for $q\le r$ and
\[
 q>\big(d(d+2)r\big)^{1/(d-1)}
\]
we have $m>p$. Over an infinite field this already rules out length $2q-1$ on a dense open set of parameter choices, by taking the finite union over patterns and primed projections. An infinite ground field has dense points in affine space over its algebraic closure. Thus the geometric upper bound can be achieved over that field.

The dimension count serves two further purposes. It identifies the scale $r^{1/(d-1)}$, and it shows how many additional variables can be included in the frame side. On a binary grid the exceptional locus can nevertheless contain every point even when its codimension is positive. To prevent this we need an estimate for its degree.

\section{An incidence bound for small grids}\label{sec:degree}

We give the degree argument in detail since replacing dimension by a naive count of rational frames would change the theorem. An upper bound on $H$ must exclude frames that first appear over extensions of the chosen field.

Degrees below are degrees of projective closures of reduced irreducible varieties. For a union we use the sum of the component degrees when stated explicitly. We use the usual dimension theorem, constructibility of images and the projective hypersurface degree inequality. See \cite{Hart,Fulton,Stacks}. For convenience we record the precise consequences needed here.

\begin{lemma}[Sections and isolated solutions]\label{lem:bezout}
Over an algebraically closed field the following hold.
\begin{enumerate}
\item If $Y\subset\A^N$ is irreducible closed of dimension $b$ and degree $\delta$, $b$ general affine hyperplanes cut out $\delta$ distinct points in any prescribed dense open subset of $Y$.
\item If $Z$ is a nonempty locally closed subset of affine space, of dimension $f$, a general affine subspace of codimension $f$ meets $Z$ in a nonempty finite set.
\item In $\A^m$, the number of distinct isolated common zeros of $m$ polynomials of degrees at most $D$, $D\ge1$, is at most $D^m$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion take the projective closure. The boundary at infinity, the complement of the prescribed open, and the singular locus all have closures of dimension less than $b$. A general complementary linear space misses these sets by the incidence dimension count. At a fixed smooth point of the closure, failure of transversality cuts out a proper closed subset in the space of complementary linear spaces through that point. Varying the point shows that the set of nontransverse choices has smaller dimension than the full parameter space. Indeed incidence with a fixed point costs $b$ dimensions, and the tangent condition costs at least one further dimension when possible. Hence a general section is reduced and has exactly the degree number of points. This argument also covers positive characteristic. When $b=0$ an irreducible reduced variety over the given field is a point.

For the second assertion, use the first on each component of dimension $f$ in the closure and avoid the smaller components and the missing boundary. For the third assertion one may work on the projective space and use successive hypersurface intersections, retaining only components of the expected dimension. From each retained component the sum of degrees of the next properly cut components is at most $D$ times its degree, by the hypersurface degree inequality. If at some stage a component through a final affine zero was contained in the next hypersurface, the local dimension at that zero could not fall to zero in the remaining number of equations. Each additional equation can lower the local dimension by at most one. Thus no isolated affine point is lost by retaining only proper intersections. A zero polynomial among the equations gives no isolated solutions when $m>0$, and a nonzero constant gives none at all.
\end{proof}

\begin{proposition}[Degree of an exceptional projection]\label{prop:degree}
Let $U\subseteq\A^P$ be a nonempty open set. Consider $m$ polynomial equations in $x\in\A^N$ and $y\in U$ of the form
\begin{equation}\label{eq:affine}
 \sum_{j=1}^N a_{ij}(y)x_j=b_i(y)
 \qquad (1\le i\le m),
\end{equation}
where the $a_{ij},b_i$ have degree at most $D$ in $y$. Assume the coefficient matrix has rank $m$ at every point of $U$. Let $Y$ be the closure of the projection of the incidence to the $x$-space. Then $Y$ is irreducible and
\begin{equation}\label{eq:degree}
 \co Y\ge m-P,\qquad
 \deg Y\le (1+D/k)^m k^P
\end{equation}
for every positive integer $k$ invertible in the ground field.
\end{proposition}

\begin{proof}
On the nonvanishing locus of each maximal minor, solve for the corresponding $m$ coordinates of $x$. This describes the incidence there as a product with affine $(N-m)$-space. The open subsets of $U$ so obtained cover it and all nonempty ones meet one another since $U$ is irreducible. The products give irreducible open subsets of the incidence, with nonempty pairwise overlaps. Hence the incidence is irreducible of dimension $N+P-m$. Its image closure is irreducible, proving the codimension bound.

Put $b=\dim Y$. The image contains a dense open set of $Y$, and on a possibly smaller dense open the fibers have dimension
\[
 f=N+P-m-b.
\]
Cut by $b$ general affine hyperplanes in the $x$-space. By Lemma~\ref{lem:bezout} we obtain $\deg Y$ distinct points of this open. Their fibers in $U$ are nonempty locally closed sets of dimension $f$. Use a common choice of $f$ general affine hyperplanes in the $y$-space to cut all of them to nonempty finite sets. Such a choice is possible since we impose finitely many dense open conditions.

The remaining coordinates after affine parametrizations are $h=N-b$ parameter coordinates and $P-f$ frame coordinates, satisfying
\[
 h=m-P+f,\qquad h+P-f=m.
\]
There are at least $\deg Y$ distinct solutions in the chosen open domain. Each is isolated in the full affine system of $m$ equations after these substitutions. An irreducible component through such a point would meet the open in a dense open subset of the component, and the solutions there are finite.

Translate the $h$ parameter coordinates so that none vanishes on any of these finitely many selected solutions. This translation, as well as each previous affine substitution, preserves the degree bounds in the two groups of variables. Replace each of the $h$ translated coordinates by the $k$th power of a new variable. This is a finite morphism and each selected solution has $k^h$ distinct preimages since $k$ is invertible and the coordinates are nonzero. The preimages are isolated because a finite map has zero-dimensional fibers. The new equations have total degree at most $D+k$. The isolated solution bound gives
\[
  (\deg Y) k^h\le (D+k)^m .
\]
Using $h\ge m-P$ proves \eqref{eq:degree}.
\end{proof}

The distinction between the two exponents in \eqref{eq:degree} is essential. The larger parameter $m$ is now charged a factor arbitrarily close to one per equation. Only $P$ is charged the larger factor $k$. For the frame problem we can make the ratio $P/m$ as small as needed by a constant change of the length $q$.

\begin{lemma}[Grid count]\label{lem:grid}
Let $Y\subseteq\A^N$ be irreducible closed of dimension $b$ and degree $\delta$. On a grid having $l$ distinct values per coordinate, the number of points of $Y$ is at most $\delta l^b$.
\end{lemma}

\begin{proof}
For $b=0$ the assertion is immediate. Otherwise choose a coordinate nonconstant on $Y$. Each of the $l$ corresponding hyperplane sections, when nonempty, has components of dimension $b-1$ and sum of degrees at most $\delta$. This follows from the dimension theorem and the hypersurface degree inequality applied to the closure. Identify the section hyperplane with affine $(N-1)$-space and apply induction to each component, then add over the $l$ possible values. There is no requirement that $Y$ be defined over the subfield containing the grid.
\end{proof}

\begin{corollary}[Binary test]\label{cor:binary}
In Proposition~\ref{prop:degree} suppose $D\ge1$ and
\begin{equation}\label{eq:growth}
 m\ge16 P\log_2(16D+2).
\end{equation}
For independent fair bits in the $N$ entries of $x$, the probability that \eqref{eq:affine} holds for \emph{some} $y\in U$ over the algebraically closed field is at most $2^{-m/2}$.
\end{corollary}

\begin{proof}
Take $k$ to be one of $16D+1,16D+2$ which is nonzero in the field. Then $\log_2(1+D/k)<1/8$ and $P\log_2 k\le m/16$. It follows that $\deg Y\le2^{m/4}$. Divide the grid count by $2^N$ and apply $\co Y\ge m-P$ to obtain the bound
\[
 2^{m/4-m+P}\le 2^{-m/2}.
\]
\end{proof}

For an empty frame domain we will simply use probability zero. In the applications the bit grid belongs to the prime field but the witness $y$ may be transcendental over that field if we allow further algebraically closed extensions. The following argument makes precise why this creates no additional cases.

\section{The same binary choices in every characteristic}\label{sec:uniform}

For the rest of the construction take $d\ge3$ fixed, $a=1/(d-1)$ and $r\ge2$. Set
\[
 w_r=\floor{\frac{r^{1+a}}{\log_2 r}}.
\]
The support size of a triple of arrays is the sum of its three support sizes, counting entries in different arrays separately.

\begin{theorem}[Uniform bound under edits]\label{thm:edits}
Let $X_0,A_0$ be two independent binary arrays of format $r^d$, meaning $d$ sides each of length $r$, with all entries independent and fair. There are constants $C_d,c_d>0$ such that for all sufficiently large $r$, with probability at least
\[
 1-2^{-c_d r^{1+a}},
\]
the following holds simultaneously over every field $F$. For all arrays $R_1,R_2,R_3$ over $\overline F$ of total support size at most $w_r$,
\begin{equation}\label{eq:all-edits}
 H\big(\cT(X_0+R_1,X_0+R_2,A_0+R_3)\big)\le C_d r^a .
\end{equation}
\end{theorem}

The restriction on the location of the changes is necessary. Allowing $r$ entries to be changed in the zero block would allow writing $\Delta_r$ directly there. Restriction to the first components of both doubled slots would then give ordinary subrank $r$. The bound concerns arbitrary changes in the \emph{other} three blocks.

\subsection{Choice of scales}

Write $D_0=d+1$ and $\ell=\log_2(16D_0+2)$. Fix a constant $C\ge2$, depending only on $d$, such that
\[
 C^{d-1}\ge 128d(d+2)\ell .
\]
Use
\begin{equation}\label{eq:parameters}
 q=\ceil{C r^a},\quad p=(d+2)rq,\quad
 m=\ceil{q^d/d},\quad w=w_r .
\end{equation}
For all sufficiently large $r$ we have $4q\le r$, $w\le p$ and
\begin{equation}\label{eq:slack}
 m\ge128\ell p.
\end{equation}
Indeed $m/p\ge q^{d-1}/(d(d+2)r)$. The variable $q$ is a frame length, unrelated to any field size.

A fixed support for the changes, of size $b\le w$, adds $b$ unrestricted coordinates to the frame space. We allow entries at these coordinates to be zero. The evaluations are still affine-linear in the random arrays, with coefficient degrees at most $d$ in the frame entries. The right-hand sides have degree at most $d+1$ in the combined frame and change variables. Hence we will use Corollary~\ref{cor:binary} with $P\le p+b\le 2p$ and $D=D_0$. Condition \eqref{eq:growth} follows from \eqref{eq:slack}. The number of supports is bounded by
\begin{equation}\label{eq:supports}
 \sum_{b=0}^w\binom{3r^d}{b}
 \le (w+1)(3r^d)^w\le 2^{2p}
\end{equation}
for all sufficiently large $r$. To see the last inequality, divide the logarithm of the middle expression by $r^{1+a}$ and use $w\le r^{1+a}/\log_2 r$. Its limit superior is at most $d$, whereas $p\ge(d+2)C r^{1+a}$.

\subsection{One frame forces two tests}

Suppose the tensor in \eqref{eq:all-edits} has a passing frame of length $4q-1$ for some support and some choices of the changes. Lemma~\ref{lem:projection} gives length $2q$ with either $U'$ or $V'$ of full column rank. Fix that projection. Use Lemma~\ref{lem:ties} to arrange distinct weights in every slot. In the first slot divide the $2q$ labels into the $q$ lower weights and the $q$ higher weights.

In the $r$ by $q$ first-slot matrix of the lower group, choose $q$ rows $J$ forming an invertible square matrix. By adding combinations of the lower vectors to the higher ones, make every $J$ coordinate in the higher group zero. All these operations are permitted by Lemma~\ref{lem:tri}. They do not affect the independent primed projection in the doubled slots, since the first slot is different from both. Keeping each group in turn gives two tests of length $q$.

\begin{description}
\item[Test I, higher group.] Delete the $J$ coordinates from the first slot. Require independence of all lists and of the chosen primed projection. Impose the $m$ prescribed evaluations for a pattern in Lemma~\ref{lem:pattern}.
\item[Test II, lower group.] Keep the full spaces. Require the same independence conditions and require the projected first list on $J$ to be invertible. Again impose the $m$ evaluations for a pattern.
\end{description}

The two patterns may differ. The assertions needed below are necessary conditions, so we allow different frames, different changes on the given support, and even different choices of the primed projection in the two tests. We use only the facts that $J$ is common and the characteristic is common.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\fill[sea!12] (0,2.1) rectangle (2.5,3.45);
\fill[rust!11] (2.5,0) rectangle (5,2.1);
\draw[ink] (0,0) rectangle (5,3.45);
\draw[ink] (2.5,0)--(2.5,3.45) (0,2.1)--(5,2.1);
\node at (1.25,3.85) {lower};
\node at (3.75,3.85) {higher};
\node at (-.55,2.77) {$J$};
\node at (-.55,1.05) {$J^c$};
\node at (1.25,2.77) {$P$};
\node at (3.75,2.77) {$0$};
\node at (1.25,1.05) {$Q$};
\node at (3.75,1.05) {$R$};
\draw[-{Stealth},rust,thick] (5.2,1.05)--(6.3,1.05);
\node[align=left,anchor=west,text=rust] at (6.35,1.05) {Test I\\reveal $J^c$};
\draw[-{Stealth},sea,thick] (5.2,2.77)--(6.3,2.77);
\node[align=left,anchor=west,text=sea] at (6.35,2.77) {Test II\\reveal $J$};
\end{tikzpicture}
\caption{The first-slot frame after elimination. The rows are displayed in the order $J,J^c$. The block $P$ is invertible and $R$ has full column rank. Test II can use $Q$, but its free coefficients on $J$ already give full variation.}\label{fig:split}
\end{figure}

\subsection{Fixing the support and the coordinate set}

We must avoid conditioning the distribution on $J$ having been chosen by a successful frame. Instead we fix an arbitrary support and an arbitrary $q$-set $J$ in advance. We bound the probability that both tests are possible in some common characteristic. Only at the end will we take a union over supports and $J$.

Reveal all entries of $X_0,A_0$ with first index outside $J$. Test I depends only on this revelation. For a fixed pattern and primed choice its probability of success in characteristic zero is at most $2^{-m/2}$. In fact the first frame now lies in the smaller coordinate space $K^{r-q}$. Independence is an open condition there. Corollary~\ref{cor:first} gives rank $m$ on this open, and Corollary~\ref{cor:binary} applies with the changes included on the frame side.

After conditioning on \emph{all} the revealed values, those with first index in $J$ are still independent fair bits. Test II allows the first frame to have arbitrary entries outside $J$, but requires that its projection onto $J$ be invertible. The first assertion of Corollary~\ref{cor:first} now gives rank $m$ even if only the unrevealed parameters are varied. The revealed terms contribute polynomials of degree at most $d$ to the new right-hand sides. Consequently the conditional probability of success of Test II in any \emph{fixed} characteristic, for one pattern and primed choice, is at most $2^{-m/2}$.

There are infinitely many possible characteristics. The point of using Test I separately is that it supplies a short enough list of primes, depending only on the first revelation, before we test the remaining bits.

\subsection{Counting exceptional primes}\label{sub:primes}

For fixed revealed values, pattern and primed choice, describe Test I by polynomial equations over $\Z$. Include the free change coordinates, the frame coordinates after deletion of $J$, and variables for left inverses of every frame matrix and of the chosen primed matrix. If $M$ has $q$ columns, the equations $LM=I_q$ with $L$ of the transposed shape express precisely full column rank over any field. Left inverses are used only in this arithmetic description. They were not added to the open domain in the degree argument.

There are at most
\[
 p+w+p+rq\le4p
\]
variables in this system. Every degree is at most $D_0=d+1$. There are at most $m+(d+1)q^2$ equations. The largest absolute value of any coefficient is bounded by a polynomial in $r$ for fixed $d$. Indeed each evaluation is an expansion over at most $3r^d$ positions with a bit coefficient or one of the free variables added to such a bit, and all independence equations have degree at most two. These are bounds on the equations \emph{before} eliminating any variable.

The solvability of a finite system over an algebraically closed field with coefficients in the prime field depends only on the characteristic. One way to see this is to use faithful flatness of field extension on the quotient algebra over the prime field. It is nonzero over one such field precisely when it is nonzero over the algebraic closure of the prime field. The ordinary Nullstellensatz then gives a point. In particular characteristic zero can be tested over $\C$.

\begin{lemma}\label{lem:kps}
If this instance of Test I fails over $\C$, the number of primes over whose algebraic closures it can hold is at most
\[
 2^{5p\log_2 D_0}
\]
for sufficiently large $r$. The list depends only on the revealed data, support, $J$, pattern and primed choice.
\end{lemma}

\begin{proof}
Use the arithmetic Nullstellensatz of Krick, Pardo and Sombra \cite[Theorem~1]{KPS}. For integer polynomials of degree at most $D_0$ in $n$ variables, with $s$ equations, logarithmic coefficient height at most $h$ and no common complex zero, the ideal over the integers contains a nonzero integer $b_*$ satisfying
\begin{multline}\label{eq:height}
 \log|b_*|\le 4n(n+1)D_0^n\\
 {}\cdot\big(h+\log s+(n+7)\log(n+1)D_0\big).
\end{multline}
Here one may omit zero equations, and a nonzero constant equation itself suffices if present. The height is the logarithm of the maximum absolute coefficient. In our system $n\le4p$, $h=O_d(\log r)$ and $\log s=O_d(\log r)$. Therefore
\[
 \log_2|b_*|\le D_0^{4p}\operatorname{poly}_d(r)\le D_0^{5p}.
\]
In the first inequality we used $q\le r$ to bound all polynomial prefactors. Any prime admitting a solution must divide $b_*$, by reducing the ideal membership identity. The number of distinct prime divisors is at most $\log_2|b_*|$. This is the quantity needed, rather than a bound on the magnitude of the largest possible prime.
\end{proof}

\subsection{Combining the probabilities}

\begin{proof}[Proof of Theorem~\ref{thm:edits}]
For fixed $J$ and support let $L_*=2L(q)$ account for the possible patterns and primed choices. With probability at most $L_*2^{-m/2}$ one instance of Test I succeeds in characteristic zero. Discard this event. For each remaining revelation, by Lemma~\ref{lem:kps} the union of the lists of possible primes has size at most $L_*2^{5p\log_2 D_0}$. Conditional on this revelation, Test II in any one listed characteristic and for any one choice still has probability at most $2^{-m/2}$. Hence the total probability for the fixed $J$ and support is bounded by
\[
 L_*2^{-m/2}+L_*^2 2^{5p\log_2 D_0-m/2}.
\]
There is no assumption of independence between the different primes.

By \eqref{eq:supports} and the bound $\binom rq\le r^q$, the probability that any array in the theorem admits a passing frame of length $4q-1$ is at most
\[
 2^{2p+q\log_2 r}
 \big(L_*2^{-m/2}+L_*^2 2^{5p\log_2 D_0-m/2}\big).
\]
The sum $q\log_2 r+2\log_2 L_*$ is $o(p)$ since $p=(d+2)rq$ and $q\le r$. Also $(2+5\log_2 D_0)p\le 7\ell p\le 7m/128$ by \eqref{eq:slack}. The displayed probability is at most $2^{-m/4}$ for all sufficiently large $r$. As $m\ge C^d r^{1+a}/d$ and $4q-2=O_d(r^a)$, the assertion follows.
\end{proof}

This proof uses the quantitative arithmetic bound at exactly one point. Ordinary spreading out of an empty complex fiber would give a finite set of possible primes for each first revelation. Finiteness without the cardinality estimate would not permit multiplying by the probability bound for the second test.

\section{Integral restrictions and sparse targets}\label{sec:sparse}

To use the preceding upper bound we also need a lower bound for ordinary subrank and concision of the resulting binary tensor in every characteristic. These are rank questions about rectangular matrices. Full row rank simultaneously in all residue characteristics will give integral right inverses, making the lower bounds valid over more general rings as well.

\begin{lemma}[Rectangular matrices]\label{lem:matrix}
Let $M$ be an $h$ by $n$ matrix of independent fair bits, where $1\le h\le n/4$. Uniformly in this range, the probability that $M:\Z^n\longrightarrow\Z^h$ is not onto is at most
\begin{equation}\label{eq:matrixprob}
 \big(1+\log_2(h!)\big)h\,2^{h-1-\floor{n/2}} .
\end{equation}
The same estimate holds with any specified entries replaced by deterministic bits if we use in place of $n$ the number of untouched columns and the hypothesis $h\le n/4$ holds with this new number.
\end{lemma}

\begin{proof}
Put $N=\floor{n/2}$. For any given characteristic, reveal the rows of an $h$ by $N$ fair-bit matrix in order. A linear space of dimension at most $h-1$ has at most $2^{h-1}$ binary vectors, since projection to a suitable set of at most $h-1$ coordinates is injective on it. The probability of a row dependence is at most $h\,2^{h-1-N}$ by the union bound.

Apply the estimate to the first $N$ columns in characteristic zero. If they have full row rank, choose a nonzero $h$ by $h$ minor by a fixed rule. Its determinant is an integer of absolute value at most $h!$ by the permutation expansion. Any prime at which the first block loses rank divides that determinant, so there are at most $\log_2(h!)$ such primes. Conditioned on the first block, the remaining columns are independent fair bits and number at least $N$. At each possible prime the same row estimate applies to those columns. This proves \eqref{eq:matrixprob} for failure of full rank over some field.

If the matrix has full rank over $\Q$, its integral cokernel is finite. If this finite group is nonzero then for some prime it has a nonzero quotient modulo that prime, contrary to full row rank after reduction. Hence the map is onto. For the last assertion simply discard all columns containing a deterministic replacement.
\end{proof}

\begin{corollary}[Uniform sparse targets]\label{cor:sparse}
For fixed $d\ge3$ and large $r$ one can choose binary arrays $X_0,A_0$ so that the following holds for every $D$ with entries in $\{-1,0,1\}$ and support size at most $w_r$. Set $(X_I,Y_I)=(0,1)$ for $D_I=1$, $(X_I,Y_I)=(1,0)$ for $D_I=-1$, and $(X_I,Y_I)=((X_0)_I,(X_0)_I)$ elsewhere. Then $T_D=\cT(X,Y,A_0)$ is concise over every field, and
\begin{equation}\label{eq:sparse}
 \floor{(r/4)^a}\le Q_F(T_D)\le H(T_D)\le C_d r^a
\end{equation}
over every field $F$ simultaneously for all these targets. There is an integral restriction of $T_D\oplus T_D$ to $D$, and $D$ lies in the geometric closure of the restrictions of $T_D$.
\end{corollary}

\begin{proof}
First choose $X_0,A_0$ at random as in Theorem~\ref{thm:edits}. The upper bound in \eqref{eq:sparse} follows on its good event since only one bit is changed at each position in $\supp D$.

For the lower bound put $s=\floor{(r/4)^a}$. Restrict slots two through $d$ of $A_0$ to their first $s$ coordinates. Varying the first input now gives an integral linear map
\[
  \Z^r\longrightarrow\Z^{s^{d-1}}.
\]
Its matrix has independent fair entries and $s^{d-1}\le r/4$. By Lemma~\ref{lem:matrix} with probability tending to one it is onto. For each $1\le i\le s$ choose an integral preimage of the coordinate unit at $(i,\ldots,i)$. Use these $s$ vectors as the columns of the first restriction. The resulting tensor is precisely $\Delta_s$. The block $A_0$ is available by Proposition~\ref{prop:cancel}, for every choice of $D$.

For concision require full row rank in all characteristics for the one-slot flattenings of $A_0,X,Y$, displayed with $r$ rows and $r^{d-1}$ columns. For the last two arrays and any fixed $D$ at most $w_r$ columns of each flattening contain a prescribed entry. The remaining columns are fair. Since $1+a<d-1$ for $d\ge3$, the number $r^{d-1}-w_r$ is asymptotic to $r^{d-1}$. The failure probability for each fixed flattening is at most $2^{-\Omega_d(r^{d-1})}$ by Lemma~\ref{lem:matrix}. The number of allowed $D$ is at most
\[
 (w_r+1)(2r^d)^{w_r}=2^{O_d(r^{1+a})}.
\]
Thus a union bound over all those targets and the $3d$ flattenings still gives probability tending to zero. No independence across targets is needed.

For any resulting $T_D$, a kernel vector in one of the first $d-2$ slots would also give a kernel vector of $A_0$. A kernel vector $(u,u')$ in the penultimate slot gives $u'=0$ by setting $v'=0$ and using concision of $Y$. Then $u=0$ by concision of $X$. In the last slot a kernel vector $(v,v')$ gives $v'=0$ by setting $u'=0$ and using $X$, and then $v=0$ by $Y$. The good events above have joint probability tending to one. Finally use $Y-X=D$ in Proposition~\ref{prop:cancel}.
\end{proof}

The corollary is uniform in the target even though it changes the tensor when the target changes. For instance, one pair of arrays works for every matching of $r$ labels in the $d$ slots, in arbitrary orders and with arbitrary signs. More generally, if the intended table is a sum of disjoint matchings, all of them can be inserted simultaneously so long as the total number of positions is at most $w_r$.

\subsection{The upper bound on two copies}

\begin{lemma}\label{lem:direct}
For tensors $S,R$ of the same order $d\ge3$ one has
\[
 H(S\oplus R)\le H(S)+m(R).
\]
\end{lemma}

\begin{proof}
Take a passing frame of maximum length for the sum. In a smallest slot of $R$ apply Lemma~\ref{lem:tri} to the projection onto the $R$ summand. Discard all labels having nonzero projection in that slot, at most $m(R)$ labels, from all lists. If none remain the conclusion holds. On the remaining labels every evaluation of the $R$ contribution is zero. Project all remaining lists onto the $S$ spaces. These lists still satisfy the weighted equations for $S$, and are independent by Remark~\ref{rem:dep}. Apply Proposition~\ref{prop:frame}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
For large $r$ we have $w_r\ge r$. Use Corollary~\ref{cor:sparse} with $D=\Delta_r$. The lower bound on one copy in that proof is integral. Proposition~\ref{prop:cancel} gives the integral two-copy restriction and the Laurent polynomial formula. The flattening argument of Section~\ref{sec:blocks} gives \eqref{eq:Bmax}. Lemma~\ref{lem:direct} with $S=R=T$ gives the final upper bound.
\end{proof}

\begin{corollary}\label{cor:rings}
For the integral $T$ of Theorem~\ref{thm:one} and every nonzero commutative ring $R$ with identity, defining $Q_R$ by substitutions of matrices over $R$, one has
\[
 \floor{(r/4)^a}\le Q_R(T)\le C_d r^a,\qquad
 r\le Q_R(T\oplus T)\le r+C_d r^a.
\]
\end{corollary}

\begin{proof}
Apply the structure map from $\Z$ for the lower bounds. For the upper bounds reduce an exact restriction along the quotient by any maximal ideal and apply Theorem~\ref{thm:one} over the residue field.
\end{proof}

These estimates concern ordinary restriction over rings. They do not require a definition of a one-parameter orbit closure over a ring or a lifting theorem from residue fields to the ring. The direction of reduction in the upper bounds is important.

\section{Geometric rank and rectangular restrictions}\label{sec:rank}

We now prove the matching general upper bounds. We recall the approach through multilinear maps used by Chen and Ye \cite{CY2}. A list of independent outputs on a product of input lists permits every prescribed array of values on those positions. For the extremal ratios one only needs the infinite-field case applied over $\overline F$ if the denominator is $H$ or $Q_K$. We also prove the finite-field comparison to obtain the same sharp estimates with $Q_F$ in the denominator.

\subsection{The zero locus of a contraction}

Write $k=d-1$ and view an order-$d$ tensor $X$ as a $k$-linear map
\[
 P:V_1\times\cdots\times V_k\longrightarrow V_d^*,
 \qquad P(x_1,\ldots,x_k)=X(x_1,\ldots,x_k,-).
\]
Let $N_0=\sum_{j=1}^k\dim V_j$. Define
\begin{equation}\label{eq:gr}
 \gr(X)=N_0-\dim Z(P),\qquad Z(P)=\{x:P(x)=0\},
\end{equation}
where the dimension is taken after extending to the algebraic closure. This is geometric rank \cite{KMZ}. Only the displayed choice of output slot is needed in this paper.

\begin{lemma}\label{lem:gr}
One has $\gr(\Delta_s)=s$ and
\[
 B(X)\le\gr(X),\qquad
 \gr(X\oplus Y)=\gr(X)+\gr(Y).
\]
\end{lemma}

\begin{proof}
For $\Delta_s$ each of $s$ products vanishes on a union of coordinate hyperplanes in its own $k$ coordinates. The systems for distinct labels involve disjoint coordinates. The total codimension is $s$. For a direct sum the zero set is the Cartesian product of the two zero sets, after regrouping coordinates, giving additivity.

Under a linear substitution in the output slot the contraction map is postcomposed by a linear map, so its kernel locus can only grow. A substitution in any input slot of $P$ can be factored into a surjection and an inclusion. Pullback by a surjection adds a free kernel factor and leaves codimension unchanged. Intersecting with a linear subspace through zero cannot increase codimension measured in that subspace. Indeed a component of maximum dimension of the original cone passes through the origin, since scalar multiplication preserves every component over an algebraically closed field. Apply the dimension theorem there, allowing a negative lower bound for intersection dimension when the assertion is automatic.

Finally, in a fixed tensor format the condition $\dim Z(P)\ge b$ is closed. For $b\ge1$ projectivize the homogeneous equations in the full direct sum of the $k$ input spaces. The projective incidence is proper over the tensor parameter space and fiber dimension at least $b-1$ is a closed condition. Empty fibers are assigned dimension $-1$. The case $b=0$ holds automatically. Hence the condition of having geometric rank at most a fixed number survives taking the closure of the restriction image. Apply this to the diagonal.
\end{proof}

This proof of the geometric rank comparison uses unrestricted orbit degenerations. It does not give a sharper upper bound for $H$ than for $B$. The new feature of Theorem~\ref{thm:one} is that this distinction between the tests attains the full possible size.

\subsection{An affine perturbation inequality}

Suppose $P:V_1\times\cdots\times V_k\to W$ is multilinear. A map $G$ on the same product is called multi-affine if it is a sum over subsets $S\subseteq[k]$ of maps multilinear in the slots of $S$ and constant in the others. The empty subset gives a constant. Its full multilinear part is the summand for $S=[k]$.

\begin{lemma}[Removing lower terms]\label{lem:remove}
Let $G$ be multi-affine with full part $P$.
\begin{enumerate}
\item Over an algebraically closed field,
$\dim Z(G)\le\dim Z(P)$, with the empty set allowed on the left.
\item Over a finite field,
$|Z(G)|\le|Z(P)|$ on the given field's points.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion, regard the product of input spaces as one affine space of dimension $N_0$. Homogenize every coordinate of $G$ to degree $k$ using a common variable. In the hyperplane at infinity this system is $P=0$. If an affine component of $Z(G)$ has dimension $b\ge1$, its projective closure meets infinity in dimension $b-1$ and lies there in the projectivization of $Z(P)$. Hence $\dim Z(P)\ge b$. Dimension zero is automatic since $P(0)=0$.

For the second assertion, fix all inputs except the first. The first-slot map has the form $x\mapsto Lx+c$. Its zero fiber is empty or a coset of $\ker L$. Omitting the constant term therefore cannot decrease the count for any fixed choice of the other variables. Summing over them shows that discarding all summands independent of slot one cannot decrease the full count. Now do this for slot two and so on, ending with exactly $P$.
\end{proof}

In the finite case the proof is valid for vector outputs and uses only the structure of a linear fiber. In particular it avoids any field-size restriction concerning degrees of equations.

\subsection{A test for arbitrary sets of positions}

For positive integers $s_j$ let $\mathcal J$ be a nonempty subset of $\prod_{j=1}^k[s_j]$ of size $b$. Put
\[
 \mathcal X=\prod_{j=1}^k V_j^{s_j},\qquad
 P_I(x)=P(x_{1,i_1},\ldots,x_{k,i_k}) .
\]
The $x_{j,i}$ are list entries, so the indices refer to different variables even if some slots have isomorphic spaces. Call $x$ successful if the $b$ vectors $P_I(x)$ for $I\in\mathcal J$ are linearly independent.

For a finite field of size $l$ define
\[
 \ar(X)=-\log_l \frac{|Z(P)(F)|}{l^{N_0}} .
\]
This is the usual analytic rank. To recover the additive-character definition, average a fixed nontrivial additive character applied to $X(x_1,\ldots,x_d)$ over the last input. The average is one when $P(x)=0$ and zero otherwise.

\begin{theorem}[Prescribed positions]\label{thm:positions}
The following bounds hold for the failure of the test above.
\begin{enumerate}
\item Over the algebraic closure the locus of unsuccessful lists has codimension at least $\gr(X)-b+1$ in $\mathcal X$. Thus if $F$ is infinite and $\gr(X)\ge b$, there are successful lists over $F$.
\item Over a field $F$ of size $l$, a uniform list fails with probability at most
\[
 \frac{l^b-1}{l-1}\,l^{-\ar(X)}.
\]
In particular successful lists exist when $\ar(X)\ge b$.
\end{enumerate}
\end{theorem}

\begin{proof}
Failure is the existence of a nonzero coefficient vector $(c_I)$ up to common scaling such that
\begin{equation}\label{eq:dep}
 \sum_{I\in\mathcal J}c_I P_I(x)=0.
\end{equation}
Fix a projective coefficient point. Choose $I_*$ with $c_{I_*}\ne0$ and normalize that coefficient to one. Hold all variables except the $k$ entries indexed by $I_*$ fixed. Every other tuple differs in at least one slot, so after this specialization its term is independent of at least one of the $k$ selected variables. The full multilinear part of the left side of \eqref{eq:dep} in those variables is precisely $P$.

By Lemma~\ref{lem:remove} the solution set for fixed coefficients over the algebraic closure has codimension at least $\gr(X)$ in $\mathcal X$, using the fiber dimension bound over the variables held fixed. The incidence including the projective coefficients therefore has dimension at most
\[
 \dim\mathcal X-\gr(X)+b-1 .
\]
Projection cannot increase dimension. The failure locus is closed by the minors, so if $\gr(X)\ge b$ its complement contains a nonempty open set. Products of an infinite field are Zariski dense after extension to its algebraic closure, giving the first assertion.

Over $F$ finite a dependence of vectors defined over $F$ may be taken over $F$ by row reduction. For each of the $(l^b-1)/(l-1)$ projective coefficient points, hold the unselected variables fixed and apply the counting assertion of Lemma~\ref{lem:remove}. This bounds the conditional probability of \eqref{eq:dep} by $l^{-\ar(X)}$. Average and take a union bound. When $\ar(X)\ge b$, the estimate is at most $(1-l^{-b})/(l-1)<1$.
\end{proof}

When the set of positions is the whole box, success is exactly the existence of a product of subspaces on which the tensor product linearization of $P$ is injective, with the indicated bases. For equal sides this is the completeness-index perspective of \cite[Theorem~1.2]{CY2}. The finite-field bound above uses a projective count of dependences. In particular it gives $\ar(X)<(\beta+1)^k$ for a nonzero $P$ of completeness index $\beta$, where $\beta$ is the maximum common list size on the full box.

\begin{corollary}[Restriction to arbitrary tables]\label{cor:tables}
If $\gr(X)\ge\prod_{j=1}^k s_j$ over an infinite field, or $\ar(X)\ge\prod_{j=1}^k s_j$ over a finite field, $X$ restricts over that field to every tensor of format
\[
 s_1\times\cdots\times s_k\times t
\]
for every $t\ge1$. The first $k$ substitutions can be fixed independently of the target and $t$.
\end{corollary}

\begin{proof}
Choose successful lists for the full box. The vector of evaluations of the independent functionals $P_I(x)$ on an input in $V_d$ ranges over the full coordinate space. Choose $t$ preimages of the desired columns of the target, one per last index.
\end{proof}

Taking $s_j=t=Q_F(X)+1$ leads to
\begin{align}
 \gr(X)&<(Q_F(X)+1)^k &&(F\text{ infinite}),\label{eq:infinite}\\
 \ar(X)&<(Q_F(X)+1)^k &&(F\text{ finite}).\label{eq:finite}
\end{align}
In particular over an algebraic closure \eqref{eq:infinite} gives the explicit bound
\[
 B(X)\le\gr(X)\le(H(X)+1)^{d-1}-1.
\]
In order three this gives $B(X)\le H(X)^2+2H(X)$ without a restriction on the initial field. The exponent two is attained up to constants in Theorem~\ref{thm:one}.

\section{Finite fields and the sharp exponents}\label{sec:finite}

For finite fields we include a proof of a comparison sufficient to pass from \eqref{eq:finite} to geometric rank. We only need an inequality with a constant depending on $k$. We make no assumption that analytic ranks converge along all field extensions.

\begin{lemma}[Point count from codimension]\label{lem:points}
Let $Z\subseteq\A^N$ be cut out by equations of degree at most $D\ge1$ and have codimension $g$ over the algebraic closure. On a grid of size $l$ per coordinate, if $l\ge D$ and $Z$ is nonempty,
\begin{equation}\label{eq:points}
 \#(Z\text{ on the grid})\le D^g l^{N-g}.
\end{equation}
\end{lemma}

\begin{proof}
Over the algebraic closure cut by $g$ successive linear combinations of the equations, starting with the full affine space. At stage $j<g$ the components retained have dimension $N-j>N-g$, so none lies in $Z$. A linear combination can be chosen nonzero on each component since the coefficient field is infinite and we avoid finitely many proper linear subspaces. Cut properly on each component and retain every irreducible component of the result. Each surviving component has dimension $N-j-1$. The sum of degrees increases by a factor at most $D$ and every point of $Z$ remains covered. After $g$ stages apply Lemma~\ref{lem:grid} to the covering components. In fact the numerical bound is valid without $l\ge D$, although it can then exceed the trivial count.
\end{proof}

\begin{lemma}[Extension estimate]\label{lem:extension}
For $F$ of size $l$ and its degree-$e$ extension $F_e$, the analytic ranks computed in the two fields satisfy
\[
 \ar_{F_e}(X)\le e^{k-1}\ar_F(X).
\]
\end{lemma}

\begin{proof}
Let $\rho$ be the density of $Z(P)$ over $F$. Sample $e$ independent vectors in each of the $k$ inputs. The chance that all $e^k$ cross choices lie in $Z(P)$ is at least $\rho^{e^k}$. Indeed start with one vector per slot and success probability $\rho$. Upon replacing the first vector by $e$ independent ones and requiring success on every choice, the new probability is the average of the $e$th power of the conditional probability given all the other slots. Jensen's inequality bounds this below by the $e$th power of the previous probability. Repeat for each of the remaining slots, conditioning on every vector outside the slot being expanded.

Use a fixed $F$-basis of $F_e$ to regard the $e$ vectors in each slot as coefficients of a uniform random vector over $F_e$. If all cross evaluations vanish then the multilinear expansion of the extension-field evaluation is zero. Hence the extension density is at least $\rho^{e^k}$. Taking negative logarithms to base $l^e$ proves the claim.
\end{proof}

\begin{proposition}[Comparison over any field]\label{prop:constant}
Put $e_d=\ceil{2\log_2(d-1)}$ and $\gamma_d=2e_d^{d-2}$. For every field $F$ and order-$d$ tensor $X$, $d\ge3$, one has
\begin{equation}\label{eq:univ}
 \gr(X)\le\gamma_d(Q_F(X)+1)^{d-1}.
\end{equation}
For infinite $F$ one can replace $\gamma_d$ by $1$ and use strict inequality.
\end{proposition}

\begin{proof}
The infinite case is \eqref{eq:infinite}. For the finite case let $k=d-1$, $l=|F|$ and $e=e_d$. Then $l^e\ge k^2$. The equations defining $Z(P)$ have total degree $k$, so Lemma~\ref{lem:points} applied on the extension grid yields
\[
 \ar_{F_e}(X)\ge (1-\log_{l^e}k)\gr(X)\ge\tfrac12\gr(X).
\]
Combine with Lemma~\ref{lem:extension} and \eqref{eq:finite}. The geometric codimension here is always calculated over the algebraic closure, which is unchanged after a finite extension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ratios}]
Let $u$ denote any of $Q_F(X),Q_K(X),H(X)$. Since $X$ is nonzero we have $u\ge1$. By Lemma~\ref{lem:gr}, Proposition~\ref{prop:constant} and the flattening bound,
\[
 \max\{B(X),Q_F(X\oplus X)/2\}
 \le \min\{r,\gr(X)\}
 \le \min\{r,2^{d-1}\gamma_d u^{d-1}\}.
\]
If $u\ge r^{1/(d-1)}$ divide the first bound $r$ by $u$. Otherwise divide the power bound by $u$. Both give $O_d(r^{(d-2)/(d-1)})$.

For large $r$, the same $T$ in Theorem~\ref{thm:one} has each denominator parameter $u\le C_d r^{1/(d-1)}$ and both numerator parameters at least $r/2$. This gives matching lower bounds even under the binary and concision requirements. For the finitely many smaller $r$ decrease the lower constant using $\Delta_1$.
\end{proof}

\begin{remark}
For $d=3$, the bound $\gr(X)\le (Q_K(X)+1)^2-1$ over the algebraic closure compares with the explicit infinite-field quadratic estimate in \cite[Theorem~1.4]{CY1}. The qualitative degree-$d-1$ theorem for every $d$ is \cite[Theorem~1.3]{CY2}. Our use of the comparison is to show that geometric degeneration and two-copy exact restriction each achieve the largest possible power growth even after their single-copy comparator has been strengthened to the cocharacter invariant.
\end{remark}

\section{Slice perturbations and concise cubes}\label{sec:slice}

We next compare quantities under perturbations that need not be sparse. A slice is a product of a linear form on one slot and a multilinear form on the other slots. The slice rank $\sr_F(R)$ is the least number of slices whose sum is $R$ over $F$. Different slices may use different distinguished slots. For background on slice rank and direct sums see \cite{BCCGNSU,Gowers,CLZ}. We need only the elementary description by subspaces.

\begin{lemma}\label{lem:vanish}
For a tensor $R$ on $V_1,\ldots,V_d$ over $F$, $\sr_F(R)$ is the minimum of $\sum_j\co W_j$ over subspaces $W_j\subseteq V_j$ on whose product $R$ vanishes.
\end{lemma}

\begin{proof}
A slice expression provides such subspaces by intersecting the kernels of its distinguished linear forms in their respective slots. Conversely take bases of the $W_j$ and complete them. Every nonzero coefficient has some basis index outside its $W_j$. Assign the coefficient to the first such slot and to that outside basis index. Grouping by the assigned pair gives at most $\sum_j\co W_j$ slices.
\end{proof}

\begin{lemma}[Diagonals on subspaces]\label{lem:diag}
If $W_j\subseteq F^s$ have codimensions $b_j$, the restriction of $\Delta_s$ to their product has subrank at least $s-\sum_j b_j$.
\end{lemma}

\begin{proof}
If necessary replace a nonpositive lower bound by zero. First choose a coordinate set $L$ of size $s-b_1$ on which projection identifies $W_1$ with $F^L$. For the remaining slots take only vectors in $W_j$ supported on $L$. Within $F^L$ these spaces have codimensions at most $b_j$ by the dimension formula. Use the inverse of the first projection in slot one. Terms outside $L$ in the diagonal vanish since every remaining slot is supported on $L$. Thus on the new spaces one has a diagonal with the first input unrestricted and the other inputs constrained as described.

Now choose coordinates on the constrained second input in the same way, constraining all other slots to those coordinates. The first remains free in this yet smaller coordinate system. Continue through the last slot. At each stage at least one other slot kills the discarded coordinates, as $d\ge2$. This yields a diagonal on at least $s-\sum_j b_j$ labels. The argument does not require disjoint pivot sets for the original subspaces.
\end{proof}

\begin{theorem}[A common perturbation bound]\label{thm:slice}
For $X,Y$ on the same spaces over $F$, put $K=\overline F$. Then
\begin{align}
 |Q_F(X)-Q_F(Y)|&\le\sr_F(X-Y),\label{eq:lq}\\
 |H(X)-H(Y)|&\le\sr_K(X-Y),\label{eq:lh}\\
 |B(X)-B(Y)|&\le\sr_K(X-Y).\label{eq:lb}
\end{align}
\end{theorem}

\begin{proof}
By symmetry we bound each value for $X$ by that for $Y$ plus the indicated cost. Write $R=X-Y$ and choose subspaces $W_j$ from Lemma~\ref{lem:vanish} over the relevant field. Write $b_j=\co W_j$.

For \eqref{eq:lq}, pull the $W_j$ back under the maps in a restriction of $X$ to $\Delta_s$, $s=Q_F(X)$. The codimensions of the preimages are at most $b_j$. The two tensors agree on these preimages, so the restriction of $Y$ there has subrank at least $s-\sum b_j$ by Lemma~\ref{lem:diag}.

For \eqref{eq:lh}, take a passing length-$s$ frame for $X$, $s=H(X)$. In each slot apply the triangular rule to projection onto $V_j/W_j$. In slot $j$ there are at most $b_j$ labels with nonzero projection after this operation. Discard the union of all these label sets in every slot, at cost at most $\sum b_j$. The remaining frame lies in the product of the $W_j$ and thus passes for $Y$. This proof keeps the weight equations intact.

For \eqref{eq:lb} put $s=B(X)$. We may assume $\sum b_j<s$. Let $\mathcal L$ be the affine space of forms on $d$ copies of $K^s$. Let
\[
 \mathcal G=\prod_j \operatorname{Gr}(s-b_j,K^s)
\]
be the product of Grassmannians. We track the subspaces on which the two forms agree before taking the limit. A limiting substitution need not exist, whereas a limiting tuple of subspaces can be chosen by projectivity.

Specifically, retain the pairs $(U,(L_j))$ coming from substitutions $\phi_j:K^s\to V_j$ with $U=X(\phi_1,\ldots,\phi_d)$ and $L_j\subseteq\phi_j^{-1}W_j$. The required dimensions can always be achieved. Let $Z$ be the closure of these pairs in $\mathcal L\times\mathcal G$. Since $\mathcal G$ is projective, the image of $Z$ in $\mathcal L$ is closed and hence contains $\Delta_s$. Fix one point of $Z$ over $\Delta_s$.

On a product of Grassmannian charts about that point there are regular choices of bases of all $L_j$, given by the usual identity-minor matrices. Evaluation of $U$ on those bases is a regular map to the smaller tensor space. Before closure this evaluation belongs to the restriction image of $Y$ in the smaller space, since on the chosen preimages $X$ and $Y$ agree. Therefore at the chosen point the evaluation of $\Delta_s$ belongs to the closure of that smaller restriction image. Lemma~\ref{lem:diag} provides a fixed further restriction of the evaluation to a diagonal of size at least $s-\sum_j b_j$. The further restriction is a linear map of tensor spaces and sends the closure into the closure of the restrictions of $Y$. This proves the last inequality.
\end{proof}

The use of projectivity in this proof keeps only subspaces in the limit. There is no need for the individual substitution maps to converge, and cancellation between divergent summands of a decomposition is harmless.

\begin{corollary}[Defect after adjoining a summand]\label{cor:defect}
For $\mu=Q_F,H,B$ respectively, use $L=F,K,K$. Then
\[
 \mu(S\oplus R)-\mu(S)\le\sr_L(R).
\]
In particular \eqref{eq:two} follows also with $\sr_K(T)$ in place of $m(T)$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:slice} to $S\oplus R$ and $S\oplus0$ in the enlarged format. Padding by zero spaces leaves every invariant unchanged. This is immediate by restricting and projecting for $Q_F$ and $B$. For $H$ project a passing frame back to the original slots and use Remark~\ref{rem:dep}. Extending a slice decomposition by zeros does not increase its cost.
\end{proof}

The ordinary subrank bound is the upper-bound direction of the single-summand gain formula of Cui \cite{Cui}. For the tensors of Theorem~\ref{thm:one} one has $\sr_K(T)=r$ by \eqref{eq:lb} applied to zero and the upper bound obtained by slicing in the first slot. Thus for $H$ the gain in Corollary~\ref{cor:defect} is at least $r-O_d(r^a)$ with $S=R=T$. The relative error tends to zero even though the second summand is prescribed.

\subsection{Stability ranges}

There are two quite different perturbation scales in the construction. By Theorem~\ref{thm:edits}, $H$ remains small for a large number of arbitrary changes in three specified blocks, though a change of this kind can destroy the intended border restriction. For example, undoing all the diagonal edits in \eqref{eq:diag} replaces the elementary curve target by zero. Theorem~\ref{thm:slice} allows dense changes in all the blocks, including the fourth, and controls both sides of the gap.

For a precise statement, take $T$ as in Theorem~\ref{thm:one} and change it to $T+R$ with $\sr_F(R)\le b$. Then
\begin{align*}
 B(T+R)&\ge r-b,\\
 H(T+R)&\le C_d r^a+b,\\
 Q_F\big((T+R)\oplus(T+R)\big)&\ge r-2b .
\end{align*}
The last inequality follows by extending two slice decompositions to the direct sum. In particular every change of slice rank $O_d(r^a)$ preserves both lower ratio estimates up to constants, for sufficiently large $r$. Conversely a perturbation of geometric slice rank $b$ that closes the gap $B-H$ must have
\[
 b\ge \frac{r-H(T)}2.
\]
This conclusion follows by applying \eqref{eq:lh} and \eqref{eq:lb} to the same perturbation.

\subsection{Completing all sides to the same size}

Padding the smaller slots by zeros would give an equal-sided example with redundant directions. In fact we can ensure concision without changing the asymptotic estimates.

\begin{theorem}[Concise cubes]\label{thm:cube}
For every fixed $d\ge3$ and all sufficiently large $r$, a single binary tensor $S$ with all sides $2r$ is concise over all fields and satisfies
\begin{align*}
 r\le B(S)&\le r+1,\\
 \floor{(r/4)^a}\le Q_F(S)&\le H(S)\le C_d r^a+1,\\
 r\le Q_F(S\oplus S)&\le H(S\oplus S)\le r+C_d r^a+2.
\end{align*}
\end{theorem}

\begin{proof}
Use the tensor $T$ constructed in Corollary~\ref{cor:sparse} for $D=\Delta_r$, including concision of its block $A_0$. For each of the first $d-2$ arguments enlarge $z_j$ to $(z_j,z'_j)$ and initially ignore the primed components. Add to this padded tensor the form
\begin{equation}\label{eq:cube}
 u_1\sum_{j=1}^{d-2}
 \left(\sum_{i=1}^r z'_{j,i}v_i\right)
 \prod_{\substack{1\le h\le d-2\\ h\ne j}} z_{h,1}.
\end{equation}
Here $u_1$ is coordinate one of the unprimed component in the penultimate slot. This is one slice with integer coefficients. Every term uses a primed coordinate among the first $d-2$ slots, and the supports of the terms with different $j$ are disjoint. The resulting tensor is binary. Restricting all $z'_j$ to zero gives back $T$. Exact restrictions cannot increase $H$, since each passing frame pulls back to lists passing the evaluation tests in the larger source, which are independent by Remark~\ref{rem:dep}. The lower bounds follow by restriction and the upper bounds by Theorem~\ref{thm:slice}, with at most two added slices in the direct sum.

For concision, a kernel vector in a doubled final slot gives a kernel vector of $T$ by setting every $z'_h$ to zero. In any earlier slot $j$, test the putative kernel vector $(z_j,z'_j)$ using the block $A_0$ with all other early vectors unprimed. This forces $z_j=0$. Put $z_h=e_1$, $z'_h=0$ for $h\ne j$, choose $u_1=1$ and vary $v$ in \eqref{eq:cube}. This forces $z'_j=0$. The empty product in order three equals one, so the same proof applies.
\end{proof}

These examples also give the growth in Theorem~\ref{thm:ratios} if one takes the maximum over concise binary tensors with all side lengths \emph{equal} and at most $r$, by using $\floor{r/2}$ as the construction parameter. We do not assert maximal border subrank for these cubes.

\section{Grouped powers and repeated sums}\label{sec:powers}

The one-parameter obstruction concerns a single copy. We contrast it with two types of repetition. Write $T^{\boxtimes n}$ for the grouped tensor power, with the $n$ inputs in each given slot combined by tensor product. Write $T^{\oplus n}$ for the direct sum. A direct sum with $b$ copies is the product $\Delta_b\boxtimes T$ up to regrouping bases. Thus a diagonal extracted from some power can supply the copies needed to turn a formal curve into an exact restriction on other powers.

For context, asymptotic subrank belongs to the theory of tensor spectra \cite{Strassen,CVZ}. See \cite{CGZ} for the subrank gap under powers and \cite{ChGZ} for border subrank of structure tensors. Polynomial interpolation in degenerations is a standard way of passing to powers. The shape of the two substitutions here gives a coefficient formula with $n+1$ terms over the integers, even if the base field has fewer than $n+1$ elements.

\begin{proposition}[Integral coefficient extraction]\label{prop:power}
For $T=\cT(X,Y,A)$ over any commutative ring with identity and $D=Y-X$, there is a restriction
\begin{equation}\label{eq:power}
 \big(T^{\boxtimes n}\big)^{\oplus(n+1)}
 \longrightarrow D^{\boxtimes n}
\end{equation}
for every $n\ge1$. The linear maps in this restriction are independent of the entries of $X,Y,A$.
\end{proposition}

\begin{proof}
Use the polynomial maps
\[
 U(t)u=(-u,tu),\qquad V(t)v=(v,tv)
\]
in the final two slots, leaving the first $d-2$ inputs unchanged. They give $tD+t^2 A$. Their tensor powers as linear maps have coefficient expansions
\[
 U(t)^{\otimes n}=\sum_{i=0}^n t^i U_i,\qquad
 V(t)^{\otimes n}=\sum_{i=0}^n t^i V_i.
\]
These are maps on tensor products of input spaces. For instance, $U_i$ is the sum over all $i$-subsets of positions of the tensor products using the primed inclusion there and the negative unprimed inclusion elsewhere.

Evaluate $T^{\boxtimes n}$ using the two polynomial maps just expanded. Equality on pure inputs and multilinearity give the output $(tD+t^2A)^{\boxtimes n}$. The coefficient of $t^n$ is $D^{\boxtimes n}$. On the input side this same coefficient is the sum of the $n+1$ restrictions with last maps $U_i,V_{n-i}$. Such a sum is a restriction of $n+1$ direct copies, by mapping each input vector to the tuple of its images in the summands. Coefficient extraction in a polynomial ring is valid in all characteristics.
\end{proof}

\begin{corollary}[Finite power bounds]\label{cor:powers}
For the tensor $T$ of Theorem~\ref{thm:one}, let $s=\floor{(r/4)^a}\ge2$ and write $L_n=\ceil{\log_s(n+1)}$. For every nonzero commutative ring $R$ with identity,
\begin{equation}\label{eq:finitepower}
 r^{n-L_n}\le Q_R(T^{\boxtimes n})\le r^n .
\end{equation}
In particular the limit of the $n$th roots is $r$. Over fields the same limit holds with $H$ in place of ordinary subrank, and $B(T^{\boxtimes n})=r^n$ for all $n$.
\end{corollary}

\begin{proof}
Use $L_n$ copies in the grouped power to restrict to $\Delta_{s^{L_n}}$, by the integral lower bound of Theorem~\ref{thm:one}. This gives at least $n+1$ direct copies of the remaining grouped power. If $n-L_n\ge1$, \eqref{eq:power} on the remaining copies requires only $n-L_n+1$ summands and gives $\Delta_{r^{n-L_n}}$. Since $s\ge2$ one has $L_n\le n$. In case of equality the required lower bound is one. The upper bound follows by reduction to a residue field and the first flattening. As $L_n/n\to0$ the limiting claim follows. For border subrank take the grouped power of the curve restricting to $\Delta_r+tA_0$, then apply the flattening bound.
\end{proof}

The lower bound gives, for instance, $Q_R(T^{\boxtimes n})\ge r^{n-1}$ for $1\le n<s$. The bound at $n=1$ is weaker than \eqref{eq:Qsmall}. The benefit appears as $n$ increases. The power bound uses copies as a resource inside a larger tensor. It does not construct a stronger one-parameter subgroup on the original tensor.

\subsection{Mixed words and a pair of complementary restrictions}

The coefficient argument need not use identical arrays in different factors of a grouped product. Suppose $T_j=\cT(X_j,Y_j,A_j)$ for $1\le j\le n$ in possibly different side lengths and $D_j=Y_j-X_j$. The same common parameter $t$ gives a product of restrictions
\[
 \mathop{\boxtimes}_{j=1}^n (tD_j+t^2 A_j).
\]
The coefficient of $t^n$ is $\boxtimes_jD_j$. Expanding the tensor products of the $U_j(t)$ and $V_j(t)$ separately as in Proposition~\ref{prop:power} proves that $n+1$ copies of $\boxtimes_jT_j$ suffice. No genericity of the factors is used. In particular, for a family of diagonal constructions with different independent choices of the arrays at the same $r$, \eqref{eq:finitepower} holds uniformly for every word of length $n$ on those tensors.

There is another useful mixed operation. Let $T_1,T_2$ have the same format as \eqref{eq:block}, and choose the prescribed blocks so that $Y_1-X_2=\Delta_r$. The two-copy restriction of Proposition~\ref{prop:cancel} uses only $Y_1$ from the first and $X_2$ from the second. Consequently $Q_F(T_1\oplus T_2)\ge r$. This holds even when $Y_i-X_i$ is different from the intended target for both individual tensors. The distinction can be made while preserving a uniform small $H$ by choosing all changes within the support budget of Theorem~\ref{thm:edits}.

\begin{example}
Take one pair of arrays $X_0,A_0$ satisfying Theorem~\ref{thm:edits} and let $X,Y$ be the adjusted arrays of \eqref{eq:diag}. Use
\[
 T_1=\cT(Y,Y,A_0),\qquad T_2=\cT(X,X,A_0).
\]
For sufficiently large $r$, changing at most $2r$ entries is permitted. Each tensor therefore has $H\le C_d r^a$. The elementary single-copy curve for either has zero constant target after rescaling, but pairing them recovers $\Delta_r$. This illustrates why cancellation in the doubled slots can be exploited between distinct tensors as well as in identical copies. We make no inference here about the best border subrank of the two individual tensors from this particular curve.
\end{example}

\subsection{Many direct copies}

For direct sums, the exact two-copy formula works in pairs and gives
\begin{equation}\label{eq:many}
 \floor{n/2}r+(n\bmod 2)s
 \le Q_F(T^{\oplus n})
 \le H(T^{\oplus n})\le (n-1)r+H(T).
\end{equation}
The upper bound is Lemma~\ref{lem:direct} applied repeatedly. The lower bound uses disjoint restrictions on the pairs and, if necessary, a single remaining summand. The border value is $nr$ by the simultaneous curve and the first flattening.

For completeness, both $Q_F$ and $H$ are superadditive under direct sums. For $Q_F$ this follows from taking direct sums of the restriction maps. For $H$ use the block diagonal product of the two cocharacters on each slot. The sum has no mixed terms and its limit is the direct sum of the two diagonal limits. For either invariant $\mu$, setting $b_n=\mu(T^{\oplus n})$, one obtains
\[
 \lim_{n\to\infty}b_n/n=\sup_{j\ge1}b_j/j .
\]
Indeed for fixed $j$ divide $n$ by $j$ and apply superadditivity to $\floor{n/j}$ blocks, using nonnegativity for the remainder. The reverse inequality for the limit superior is immediate. Thus \eqref{eq:many} places these two rates between $r/2$ and $r$, even when each one-copy value is only of order $r^a$. The same proof does not decide either exact rate.

\section{The cost of changing the one-parameter value}\label{sec:cost}

The logarithm in the support budget of Theorem~\ref{thm:edits} has a concrete meaning over a fixed finite field. It is the number of symbols one can specify by choosing a single row from a suitable list. We show that the budget is of the correct order even for tensors that already have maximal border subrank and an exact two-copy restriction.

For a field $F$ and a tensor $T$ in the block format \eqref{eq:block}, let $e_F(T,s)$ be the least number of scalar entries one must change in the three blocks $X,Y,A$ to obtain $Q_F\ge s$. The zero block must remain zero. Write $e_F^A(T,s)$ for the corresponding cost when only the block $A$ may change. The changes are over $F$. If no such changes exist use infinity. These quantities depend on the displayed bases and on which blocks are available. We also write $e_K^{\rm hm}(T,s)$ for the cost with the three blocks allowed, changes over $K=\overline F$ and target condition $H\ge s$.

\begin{theorem}[Cost of edits over fixed finite fields]\label{thm:cost}
There are choices of the binary tensors $T$ in Theorem~\ref{thm:one} and a constant $L_d>0$ such that for $s_r=\ceil{L_d r^a}$ and every fixed finite field $F$,
\begin{equation}\label{eq:cost}
 e_K^{\rm hm}(T,s_r)\le e_F(T,s_r)\le e_F^A(T,s_r)
   \ll_{d,|F|} \frac{r^{1+a}}{\log_2 r},
\end{equation}
and the first quantity is $\gg_d r^{1+a}/\log_2 r$. In characteristic two the upper bound can be obtained using binary changes only, with constant depending only on $d$, even over an infinite field of that characteristic. The changes giving the upper bound preserve border subrank $r$, concision and the restriction of two copies to $\Delta_r$.
\end{theorem}

\begin{proof}
Use the arrays chosen on the joint good event in the proof of Corollary~\ref{cor:sparse}. Take $L_d>C_d$ for the particular $C_d$ in Theorem~\ref{thm:edits}. Since at most $r$ entries have been altered to enforce $Y-X=\Delta_r$, any further $w_r-r$ changes in the three permitted blocks are still within the range of that theorem. This uses a union of supports and holds even when one of the changes cancels a previous change. Hence $e_K^{\rm hm}(T,s_r)>w_r-r$, giving the lower bound. The first two inequalities in \eqref{eq:cost} follow from the definitions.

We give the upper bound for an arbitrary initial $A$ over a field of size $l$. Put $s=s_r$. For sufficiently large $r$ depending on $d,l$, $s\le r$ and
\[
 b=\floor{\log_l(r/s)}\ge1.
\]
Partition $[s]$ into $h=\ceil{s/b}$ groups of size at most $b$. For each group list all nonzero vectors of $F^s$ supported in that group. There are at most
\[
 h(l^b-1)\le s l^b\le r
\]
vectors in total. Use them as rows of an $r$ by $s$ matrix $M$, adding zero rows to reach $r$ if needed. Every vector of $F^s$ is a sum of at most $h$ rows from this matrix, one row for each nonzero group component.

Use $M$ as the first input substitution of $A$, and the first $s$ coordinate inclusions in the other $d-1$ slots. For each tuple of the last $d-1$ labels, the column of $s$ outputs is $M^{\mathsf T}$ times a column of $r$ original entries of $A$. Compute the difference of the desired column of $\Delta_s$ and this output. Express it as a sum of at most $h$ listed rows. Adding one to the input column at the selected row positions implements exactly that difference. Different tuples use disjoint input columns. The resulting cost is bounded by
\[
 h s^{d-1}\le s^d/b+s^{d-1}
      \ll_{d,l} r^{1+a}/\log_2 r.
\]
Here $s^d=O_d(r^{1+a})$, $s^{d-1}=O_d(r)$, and $b$ grows as $(1-a)\log_l r$ up to an additive constant depending on $d,l$. In characteristic two use the same construction over $\FF_2$, where adding one flips a bit. The exact restriction then holds over every field of that characteristic.

Only $A$ has been altered. The moving and two-copy identities still use the same $Y-X=\Delta_r$, and the first flattening still has the same upper bound. Concision in the doubled slots uses only $X,Y$ as in Corollary~\ref{cor:sparse}. In each of the first $d-2$ slots the flattening has rank at least $r$ because the new tensor still has border subrank $r$. Thus the changes preserve all the stated properties.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.78cm,y=.63cm,every node/.style={font=\small}]
\foreach \i/\v in {0/1,1/0,2/1,3/0,4/1,5/0,6/1,7/1,8/0}{
\pgfmathtruncatemacro{\u}{mod(\i,3)}
\pgfmathtruncatemacro{\j}{int(\i/3)}
\fill[sea!10] (\i,0) rectangle ++(1,1);
\draw[ink] (\i,0) rectangle ++(1,1);
\node at (\i+.5,.5) {$\v$};
\fill[rust!10] (\i,4-\j) rectangle ++(1,1);
\node at (\i+.5,4.5-\j) {$\v$};
}
\foreach \i in {0,1,...,8}{
\foreach \j in {0,1,2}{
\pgfmathtruncatemacro{\grp}{int(\i/3)}
\draw[ink!65] (\i,4-\j) rectangle ++(1,1);
\ifnum\grp=\j\else\node[ink!60] at (\i+.5,4.5-\j) {$0$};\fi
}}
\foreach \x in {3,6}{\draw[ink,thick] (\x,2)--(\x,5);}
\node[anchor=east] at (-.2,3.5) {selected rows};
\node[anchor=east] at (-.2,.5) {correction};
\draw[-{Stealth},sea] (4.5,1.95)--(4.5,1.05);
\end{tikzpicture}
\caption{A correction on nine labels using groups of three. Each shaded row fragment is selected from the list of nonzero vectors of its group. The same list of rows is reused for every column of the target.}\label{fig:rows}
\end{figure}

The dictionary argument for the upper bound did not use the random choice of the entries. In fact with the same matrix $M$ the entire correction can be performed for any prescribed table on $s^d$ positions. The lower bound, in contrast, tests for the existence of \emph{any} frame and permits witnesses over an algebraic closure even when the arrays themselves are binary. The match between these two bounds explains why simply enlarging the union bound on supports cannot give uniform resistance at higher scales over a fixed finite field.

\section{Further questions}\label{sec:questions}

\paragraph{Leading constants.}
For three-tensors of smallest side $r$ the upper bound in Section~\ref{sec:rank} gives
\[
 \frac{B(X)}{H(X)}\le
  \min\{r/H(X),H(X)+2\}\le\sqrt{r+1}+1
\]
for $X\ne0$. The same upper bound holds for the normalized two-copy ratio with $H(X)$ in the denominator. What are the limiting upper and lower constants after division by $\sqrt r$? The loss in the construction comes partly from discarding labels in the projections and partly from obtaining a common arithmetic choice. Even over a single algebraically closed field the frame dimension estimate leaves a gap in the constants.

\paragraph{Full cubical border subrank.}
The concise cubes of Theorem~\ref{thm:cube} have border subrank close to half the common side. It would be interesting to determine the least $H$ among concise cubes with border subrank equal to the entire common side. Enforcing this equality removes the extra dimensions in which the two moving restrictions in Figure~\ref{fig:blocks} are embedded. If one further imposes border rank at most the common side, the orbit problem changes completely. A tensor in that case lies in the diagonal orbit closure and contains the diagonal in its own orbit closure. The two orbit closures coincide, so their dense constructible orbits intersect. Thus such a tensor is itself equivalent to the diagonal. For the geometry of minimal border rank see \cite{JLP}.

\paragraph{Rates of repeated sums.}
Is there a construction with $H(T)=O_d(r^{1/(d-1)})$, $m(T)=r$, and ordinary direct-sum rate $r-o(r)$? The paired construction gives a rate at least $r/2$. The grouped powers in Corollary~\ref{cor:powers} already have the maximal exponential rate. An improvement for direct sums would have to address a different operation.

\paragraph{Effective choices.}
The arrays in Theorem~\ref{thm:edits} are chosen by a uniform probability bound. Once chosen, the maps extracting the border and two-copy diagonals are explicit and sparse. The proof does not provide a polynomial-time method for selecting the arrays. A direct construction over a fixed finite field that withstands the geometric frame tests, even without uniformity across characteristics, would be useful.

\paragraph{Provenance.}
This manuscript was developed and written with generative AI under human direction. The mathematical review was AI-assisted. No independent human verification or formal verification is claimed.

\end{document}